\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdfauthor={Alexander Kolpakov}]{hyperref}
\newcommand{\Rring}{\mathbb Z[\zeta]}
\DeclareMathOperator{\av}{av}
\DeclareMathOperator{\GM}{GM}
\DeclareMathOperator{\nd}{nd}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{\textbf{Inside a Random Principal Ideal}\\[.25em]\large Exact shortest vectors in power-of-two cyclotomic rings}
\newcommand{\paperbyline}{Alexander Kolpakov — Advent 2026}
\author{\paperbyline}
\date{}
\usepackage{iftex}
\ifPDFTeX
  \usepackage{newpxtext,newpxmath}
\else
\fi
\usepackage{xcolor}
\definecolor{PublicationLink}{HTML}{154B64}
\hypersetup{colorlinks=true,allcolors=PublicationLink}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\raggedright}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .6ex minus .3ex}{.9ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.6ex plus .2ex}
\makeatletter
\@ifclassloaded{book}{%
  \usepackage{fancyhdr}%
  \pagestyle{fancy}\fancyhf{}%
  \fancyhead[LE,RO]{\small\thepage}%
  \fancyhead[RE]{\small\itshape\nouppercase{\leftmark}}%
  \fancyhead[LO]{\small\itshape\nouppercase{\rightmark}}%
  \setlength{\headheight}{14pt}%
  \titleformat{\chapter}[hang]{\normalfont\huge\bfseries\raggedright}{\thechapter}{.65em}{}%
  \titlespacing*{\chapter}{0pt}{1.25\baselineskip}{1.15\baselineskip}%
}{}
\makeatother
\AtBeginDocument{%
  \setlength{\parindent}{1.15em}%
  \setlength{\parskip}{0pt plus .4pt}%
  \setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\begin{document}
\maketitle
\begin{abstract}
How can we find the shortest multiples of a polynomial when we know
only a basis of the lattice they form? We consider multiplication
modulo \(X^n+1\), with \(n\) a power of two, and measure length by the
Euclidean norm of the coefficients. Suppose the hidden polynomial is
drawn with independent coefficients from a fixed centered, bounded,
nonconstant integer distribution. On a fraction \(1-o(1)\) of draws,
a quantum algorithm finds every shortest nonzero vector in expected
\(n^{O(\log n)}\operatorname{poly}(\beta)\) time with zero output error,
where \(\beta\) is the input bit length. An arbitrary ideal basis
suffices, as does a Gram matrix together with the action of \(X\).
The proof pairs the squared absolute values of the hidden polynomial
at opposite roots \(\omega,-\omega\). From the lattice data we recover
candidates for their ratio and sum, then use a verified generator
basis to enumerate every tie.
For sparse ternary coefficients of density \(\theta\), separate
algorithms have running times averaged over all nonzero draws.
Up to polynomial factors these are \(\exp(O(n\sqrt\theta))\)
classically for the entire shell and \(\exp(O(n\theta^{2/3}))\)
quantumly for one shortest vector with bounded error.
\end{abstract}

\section{The problem}
Consider integer polynomials with the rule \(X^4=-1\). Multiplication
by \(X\) rotates the four coefficients and changes the sign of the
coefficient that wraps around. Let \(v=2+X\) and \(w=Xv\). The four
rotations of \(v\) form a basis for the set of all its multiples.
Someone giving us that lattice can replace its first two basis vectors
by \(v+Mw\) and \(v+(M+1)w\) for any integer \(M\). The new columns
span the same lattice because their difference is \(w\), and subtracting
\(Mw\) from the first gives \(v\). Both displayed columns can be very
long. How can we recover \emph{all} the shortest vectors from such a
basis?

In degree \(n\) we use \(R=\mathbb Z[X]/(X^n+1)\). The unknown polynomial
\(f\) generates the ideal \(fR=\{fg:g\in R\}\), the lattice of all
its multiples. The input may give their coefficients in a basis, or it
may give just two matrices in that basis. The Gram matrix \(G\) tells
us the squared length \(u^{\mathsf T}Gu\) of an integer column \(u\).
The matrix \(J\) tells us which column represents its rotation by \(X\).
For every nonzero \(u\), its \(n\) rotations are independent over
\(\mathbb Q\), since a dependence would yield a nonzero polynomial of degree
less than \(n\) that annihilates \(u\) in the field
\(\mathbb Q[X]/(X^n+1)\). The rotations also have the same length.
Consequently one shortest vector gives \(n\) independent vectors of
that length. Other shortest vectors can still occur, and the algorithm
must find those as well.

Why should a random generator help when we are never given its
coefficients? Evaluate each lattice word at the \(n\) complex roots
\(\omega\) of \(X^n+1\). In these coordinates multiplication by \(f\)
multiplies the value at \(\omega\) by \(f(\omega)\). A basis made from
the rotations of \(f\) therefore has a geometry governed by the \(n\)
numbers \(|f(\omega)|^2\). On typical draws this geometry makes a
complete search affordable. The problem is to find a generator with
that property using only the input lattice. The quantum steps below
produce candidates. A classical computation checks each candidate and
enumerates the lattice points through a squared length already
attained by a nonzero word. This last step proves shortestness and
counts every tie.

Write \(\zeta=\exp(\pi i/n)\), \(K=\mathbb Q(\zeta)\) and \(R=\Rring\). For \(u=\sum_{j<n}u_j\zeta^j\) put \(\|u\|_0^2=\sum_j u_j^2=\av(u\bar u)\), where \(\av\) is the average over all embeddings of \(K\). Write \(\GM\) for geometric mean of positive conjugates. The \emph{shortest shell} is the set of all nonzero vectors attaining the least squared length.
\begin{theorem}\label{thm:main}
Let \(n\) grow through powers of two. Draw \(f_j\) independently from the same fixed centered bounded integer distribution of positive variance. Present \(fR\) in its coefficient metric, up to an arbitrary positive rational scale, by an ideal basis, or by a Gram matrix \(G\) and the matrix \(J\) of multiplication by \(\zeta\) in an arbitrary integral basis. On a fraction tending to one of the draws, the algorithm finds the complete shortest shell and witnesses for all successive minima in zero-output-error expected quantum time \(n^{O(\log n)}\operatorname{poly}(\beta)\), where \(\beta\) is the written input length.
\end{theorem}
The probability concerns the draw of \(f\). For each good draw, the expected time concerns the algorithm's randomness and is uniform over changes of basis. Fair signs and uniform ternary coefficients are examples of the fixed-law theorem. Its time bound applies to the good draws. Section~\ref{sec:sparse-ternary} separately bounds the mean over every nonzero draw from the sparse ternary law. The solver never needs the sampled coefficients or their variance. An ideal basis gives \(G,J\) by rational linear algebra. Any nonzero vector and its first \(n-1\) rotations are independent, so a shortest vector yields witnesses at all successive minima.

The short-generator problem provides a comparison. Cramer, Ducas, Peikert and Regev recover a short generator from another generator differing by a cyclotomic unit under a logarithmic concentration hypothesis \cite[Theorem 4.1]{cdpr}. Conjugate quotients and subfield reduction also appear in earlier principal-ideal algorithms \cite[Section 3]{subfield}. Here we start from the marked Gram and verify shortestness among all vectors. We use the canonical-filtration and ball-listing theorems of \cite{galactic}, prescribed-generator recognition of Lenstra and Silverberg \cite{lensil}, and classical enumeration \cite{fp}. The new step is the use of a dyadic residue and the statistics of two conjugates to recover the missing Hermitian value.

\section{What the marked input determines}
The matrix \(J\) lets us recover polynomial coordinates, even when
the input gives only matrices. Choose any nonzero column
\(e\in\mathbb Z^n\) and form \(T=(e,Je,\ldots,J^{n-1}e)\).
The independence argument in the opening gives \(\det T\ne0\).
Identify a column \(a\in\mathbb Q^n\) with
\(\sum_{j<n}a_j\zeta^j\in K\). The vector with polynomial coordinates
\(a\) has original coordinates \(Ta\), and applying \(J\) corresponds
to multiplying \(a\) by \(\zeta\). The vectors of the input lattice
correspond exactly to \(I=T^{-1}\mathbb Z^n\). This is a
\emph{fractional ideal} because it is closed under multiplication by \(R\),
and one common integer denominator puts it inside \(R\).

The metric must be transferred as well. Write
\(\langle u,v\rangle=u^{\mathsf T}Gv\) for the pairing in input
coordinates and \(q(u)=\langle u,u\rangle\) for squared length. The element
\[
   \alpha=\sum_{k=0}^{n-1}\langle e,J^ke\rangle\zeta^k
\]
satisfies \(\langle Ta,Tb\rangle=\av(\alpha a\bar b)\), where the
bar denotes complex conjugation. Indeed, \(\av(t\zeta^{-k})\)
extracts coefficient \(k\) of \(t\) because the average of the conjugates
of \(\zeta^j\) vanishes for \(0<|j|<n\). The definition of \(\alpha\)
gives the claimed identity for \(a=1,b=\zeta^k\). Rotation invariance
and bilinearity then give it for all \(a,b\). Symmetry gives
\(\bar\alpha=\alpha\), since
\(\langle e,J^{n-k}e\rangle=-\langle e,J^ke\rangle\) for \(0<k<n\).
Positive definiteness says that every real conjugate of \(\alpha\)
is positive.

For input basis columns \(u_i,u_j\), the same calculation recovers
every coefficient of
\(\alpha(T^{-1}u_i)\overline{(T^{-1}u_j)}\)
as \(\langle u_i,J^k u_j\rangle\). The integer span of these field elements is the
\emph{value ideal} \(V=\alpha I\bar I\). A basis for \(V\) is
computed by clearing denominators and reducing the coefficient
matrix to integer column Hermite normal form. These operations take
polynomial time in the written bit length.

The ideal arithmetic below also uses inverses and norms. The inverse
\(A^{-1}\) consists of the \(t\in K\) for which \(tA\subseteq R\),
a condition that can be imposed on a basis of \(A\). The absolute
ideal norm \(N(A)\) is the covolume of \(A\) divided by that of \(R\)
in the power basis. For integral \(A\) this is the index \([R:A]\).
Working locally at a prime ideal means allowing denominators outside
that prime. This permits the residue calculation at the prime over two
to be made separately from all odd primes.

In the hidden presentation \(I=vR\), so \(V=hR\) with \(h=\alpha v\bar v\). Up to the common scale the conjugates of \(h\) are \(|f(\zeta^a)|^2\) for odd \(a\bmod 2n\). The ideal \(V\) is known. The particular generator \(h\) is the quantity we seek. Its mean divided by its geometric mean tends in probability to \(e^{\gamma_{\rm E}}=1.78107\ldots\), where \(\gamma_{\rm E}\) is Euler's constant. The ratio and sum below have limiting geometric-mean bounds that permit recovery from their ideals.
\section{Recovering a generator from its conjugate ratio and sum}
\label{sec:acquisition}

Take \(n\ge4\), let \(\tau(\zeta)=-\zeta\), and retain \(I,\alpha,V=hR\) from the previous section. The ratio \(y=h/\tau h\) need not belong to the ring of integers. Its ideal and a congruence class in that ideal can nevertheless be computed.

\subsection{A congruence for the ratio}

The known ideal \(A=V(\tau V)^{-1}\) equals \(yR\) and has absolute norm one. Let \(\mathfrak p=(\pi)\), \(\pi=1-\zeta\), be the unique prime over two, with \(v_{\mathfrak p}(2)=n\). On \(R\) the automorphism \(\tau\) is the identity modulo \(2R\), as one sees on the power basis. This congruence extends to the localization \(R_{\mathfrak p}\). Write \(h=\pi^m u\) there with \(u\) a local unit. Since \(K/K^+\) is totally ramified at two and \(h\in K^+\), the integer \(m\) is even, including for fractional \(V\). The global unit \(\pi/\tau\pi\) differs from one by an element of \(\mathfrak p^{n-1}\), because \(\pi-\tau\pi=-2\zeta\). Its square is one modulo \(2R\). It follows that
\[
    y=(\pi/\tau\pi)^m u/(\tau u)\equiv1\pmod{2R_{\mathfrak p}} .
\]

We can therefore compute \(r\in A\) such that \(y\in r+2A\). Indeed \(A_{\mathfrak p}=R_{\mathfrak p}\), so an odd integer \(D>0\) clears the denominators of \(A\). The integral ideal \(DA\) is coprime to \(2R\). Solve \(s\in DA,\ s-D\in2R\) by integer linear algebra and take \(r=s/D\). Then \(y-r\) belongs to \(2A\) at \(\mathfrak p\), and at every other prime this follows from \(y,r\in A\). The same \(r\) works for every totally positive generator of \(V\).

\subsection{A polynomial that vanishes at the ratio}

For a Euclidean lattice \(L\), write \(\nd(L)=\det(L)^{1/\operatorname{rank}L}\), where \(\det(L)\) is its covolume. The first nonzero term \(S\) of the canonical lattice filtration is semistable, with \(\nd(S)\le\nd(L)\). Semistability means that every nonzero sublattice of \(S\) has normalized determinant at least \(\nd(S)\). The filtration is invariant under isometries. For a marked dyadic module of fixed ring rank, Corollary~9.9 of \cite{galactic} computes it with a verifiable certificate in expected \(2^{O(\log^2(2n))}\) times a polynomial in the input bit length. We use these facts as follows.

\begin{lemma}\label{lem:acq-evaluation}
Let \(M\) be a marked \(R\)-lattice with a Hermitian metric at each embedding. Suppose a \(K\)-linear functional on its span maps \(M\) into \(R\) and has operator norm at most \(U_\sigma\) at \(\sigma\), using the coefficient norm on the target. If \(\nd(M)\GM_\sigma U_\sigma<1\), the functional vanishes on the first nonzero filtration term of \(M\).
\end{lemma}
\begin{proof}
The term \(S\) is preserved by the isometry \(\zeta\), so its rational span is a \(K\)-space. If the restriction were nonzero, divide \(S\) by its saturated kernel and use the orthogonal quotient metric. Covolumes multiply across this quotient. Semistability of \(S\) thus gives \(\nd(S/\ker)\le\nd(S)\), also when the kernel is zero. The quotient has field rank one. Its map to \(K\) scales the normalized determinant by at most \(\GM_\sigma U_\sigma\), since the volume multiplier on each complex line is the square of its length multiplier. The image is a nonzero integral ideal and has normalized determinant at least one in the coefficient norm. This contradicts the hypothesis.
\end{proof}

\begin{proposition}\label{prop:acq-ratio}
Fix an integer \(d\ge2\). A single filtration computation at ring rank \(d\) yields a polynomial of degree at most \(d-1\) vanishing at all ratios \(y=h/\tau h\) that satisfy
\begin{equation}\label{eq:acq-ratio-bound}
       \sqrt d\left(\frac{\GM_\sigma(1+\sigma y)}
                          {2^{3/2-1/d}}\right)^{d-1}<1 .
\end{equation}
\end{proposition}
\begin{proof}
Use the lattice of polynomials
\[
        M=\bigoplus_{j=0}^{d-1}(2A)^{-j}(T-r)^j .
\]
At \(T=y\) every term takes an integral value. To choose a metric, let \(C_j\) be the Chebyshev polynomial \(C_j(\cos t)=\cos(jt)\). Make the following rational polynomials orthonormal at every embedding:
\[
   Q_j(T)=(1+T)^{d-1}C_j\!\left(\frac{2T}{1+T}-1\right),
       \qquad 0\le j<d .
\]
The substitution \(P(U)\mapsto(1+T)^{d-1}P(T/(1+T))\) is triangular of determinant one in monomial coordinates. The leading coefficient of \(C_j(2U-1)\) is \(2^{2j-1}\) for \(j\ge1\), and \(C_0=1\). The coefficient determinant of the \(Q_j\) is consequently \(2^{(d-1)^2}\) in absolute value. On the lattice side translation by \(r\) has determinant one, and \(N(2A)=2^n\). Taking the \(nd\)-th root of the covolume in the chosen metric gives
\[
              \nd(M)=2^{-(d-1)/2}\,2^{-(d-1)^2/d}.
\]
For every \(t>0\) the Chebyshev argument lies in \([-1,1]\). Hence the evaluation norm \((\sum_j |Q_j(t)|^2)^{1/2}\) is at most \(\sqrt d(1+t)^{d-1}\). Lemma~\ref{lem:acq-evaluation} gives the claim for any nonzero polynomial of the first filtration term.
\end{proof}

Factor the returned polynomial over \(K\) and retain its totally positive real roots \(y\) satisfying \(y\tau y=1\), \(yR=A\) and \(y-r\in2A\). We take \(d=128\). When \(\log\GM_\sigma(1+\sigma y)\) tends to one, the logarithm of the left side of \eqref{eq:acq-ratio-bound} tends to
\(\tfrac12\log128+127[1-(3/2-1/128)\log2]<-1.93\).

\subsection{Decoding the sum in the smaller field}

Put \(K_0=\mathbf Q(\zeta^2)=K^\tau\), \(R_0=\mathcal O_{K_0}\). For each candidate ratio form the fractional ideals
\[
             W=(1+1/y)V,\qquad W_0=W\cap K_0 .
\]
Contraction is an intersection of rational lattices. On the true branch \(z=h+\tau h\) belongs to \(K_0\), and \(W=zR\). It follows that \(W_0=zR_0\). In particular \(g=N_{K_0/\mathbf Q}(W_0)^{\,2/n}\) equals \(\GM_\sigma\sigma z\), whether the average is taken in \(K_0\) or \(K\). This equality preserves the scale of the actual sum throughout the degree reduction.

\begin{proposition}\label{prop:acq-sum}
Choose a rational \(b\) with \(|b-4g/3|\le g/n\) by rational root approximation. A rank-one list-decoding call over \(R_0\) includes the true \(z\) whenever
\[
                   \bigl(\av_\sigma|\sigma z-b|^2\bigr)^{1/2}
                            \le 20g/21 .
\]
\end{proposition}
\begin{proof}
Multiplication by \(\zeta^2\) is an isometry of \(W_0\) in coefficient norm and acts irreducibly over \(\mathbf Q\). Its first canonical filtration term must therefore have full rank and, being saturated, equals \(W_0\). The least normalized determinant among its nonzero sublattices is \(\nd(W_0)=g\). The arbitrary-center decoder of \cite[Theorem~B(a)]{galactic}, with parameter \(21/20\) and target \(b\), has guaranteed radius at least \(20g/21\) and a constant list bound.
\end{proof}

For our filter distribution, \eqref{eq:filter-spectrum} gives the conjugates of \(z\), divided by a common positive number, limiting mean \(2\), variance \(2\), and geometric mean \(g_*=\exp(1-\gamma)\), where \(\gamma\) is Euler's constant. It also gives \(\log\GM_\sigma(1+\sigma y)\to 1\), since \(1+y=z/(\tau h)\). The limiting distance from the chosen center divided by \(g\) is then
\[
             \sqrt{2/g_*^2+(2/g_*-4/3)^2}<0.927<20/21 .
\]
For every returned sum require total positivity and \(zR_0=W_0\), then set \(h'=z/(1+1/y)\). Test \(h'R=V\) and use \cite[Theorem~1.3]{lensil} on \(I\) to find \(v'\) with \(v'R=I\) and \(v'\bar v'=h'/\alpha\), when one exists. Both identities are checked in the original ideal. The rotations of a verified \(v'\) give an integral basis for the physical enumeration of Section~\ref{sec:random-principal-probability} \cite{fp}. All ideal operations, factorizations and Gram constructions cost polynomial time in their written data at fixed \(d\). There are at most 127 ratio roots and one fixed-parameter decoding call per root. The quantum routines may report failure and can be repeated. The successful lists and the subsequent basis checks thus give the stated fixed-rank time bound without assuming that a candidate generator itself is shortest.

\subsection{Checking a generator and returning lattice vectors}

An ideal has many generators. Replacing a generator \(v\) by
\(v\varepsilon\), for a unit \(\varepsilon\in R^\times\), changes
its squared length from \(\av h\) to
\(\av(h\varepsilon\bar\varepsilon)\), and leaves its ideal and its
shortest shell fixed. Section~\ref{sec:acquisition} finds candidates
for the value \(h\) as follows. The certified filtration computation
on a polynomial lattice gives a polynomial over \(K\) having the true
ratio \(y=h/\tau h\) as a root whenever
\eqref{eq:acq-ratio-bound} holds. For each retained root, the
smaller-field decoder receives an ideal and a rational center. A
successful call returns every ideal element in its guaranteed ball,
including the true sum \(z=h+\tau h\) under the distance bound in
Proposition~\ref{prop:acq-sum}. Both quantum operations can signal
failure and be retried \cite[Definition~9.8, Corollary~9.9 and
Theorem~B(a)]{galactic}. The sampler these results use is supplied by
\cite[Corollary~1.5 and Lemma~9.6(c)]{galactic}.

Each pair \((y,z)\) proposes \(w=z/((1+1/y)\alpha)\).
After checking total positivity and \(I\bar I=wR\), the deterministic
algorithm of \cite[Theorem~1.3]{lensil} decides in polynomial time
whether some \(v\) generates \(I\) and has \(v\bar v=w\), and produces
one when it exists. With \(c=Tv\), form the integral matrix
\(F=(c,Jc,\ldots,J^{n-1}c)\). The identity \(I=vR\) gives
\(\lvert\det F\rvert=1\). Consequently integer columns enumerated in
\(H=F^{\mathsf T}GF\) return to the original basis simply by
\(u\mapsto Fu\). The axis cap \(q(c)\) contains a nonzero word.
Enumerating all words through that cap, discarding zero and keeping
all ties at the smallest grade certifies the answer. Any verified
generator for which the cost test in
Section~\ref{sec:random-principal-probability} passes suffices.

This distinction matters for the time bound. The distribution of
the hidden generator is used to prove that a fast basis will be found
on a fraction \(1-o(1)\) of draws. The solver checks its enumeration
cost from the diagonals of \(H\) and \(H^{-1}\) on the basis it
actually finds. One may interleave the repeated quantum passes with
ordinary exact enumeration in the given basis through
\(\min_i G_{ii}\), alternating equal numbers of computation steps.
This also terminates on exceptional nonzero inputs and costs at most
a constant factor on the good ones. A bound on the mean over the draw
itself requires control of the exceptional costs. The sparse ternary
argument in Section~\ref{sec:sparse-ternary} obtains such control by
charging the search to the actual support size.

\subsection{An ideal specified by one congruence}
\label{sec:random-congruence-example}

Take \(R=\mathbb Z[X]/(X^4+1)\) with the coefficient norm, and give
the solver the lattice
\[
 I=\{u\in R:u(-2)\equiv0\pmod {17}\}.
\]
Evaluation is well-defined since \((-2)^4+1=17\), and maps onto
\(\mathbb Z/17\mathbb Z\). For the calculation on paper, take
\(f=2+\zeta\). Its field norm is \(17\), so the inclusion \(fR\subset I\)
and equality of indices give \(I=fR\). With \(s=\zeta+\zeta^{-1}\) we
have \(s^2=2\) and \(\tau s=-s\). In the given coefficient metric,
\[
 h=5+2s,\qquad y=\frac{5+2s}{5-2s}=\frac{33+20s}{17},
 \qquad z=10 .
\]
The denominator illustrates why the first stage works in the
fractional ideal \(A=V/(\tau V)\). Here \(17\in A=yR\) since
\(17/y=(5-2s)^2\in R\), and \((y-17)/y=-32+20s\in2R\).
Thus \(17+2A\) is the required residue class. The geometric mean
\(\GM(1+y)=10/\sqrt{17}\) makes the logarithm of the left side of
\eqref{eq:acq-ratio-bound} less than \(-16\) at \(d=128\).
On this branch \((1+1/y)V=10R\). Its contraction to \(\mathbb Z[i]\)
is \(10\mathbb Z[i]\). Taking the center \(40/3\) puts the sum at
distance \(10/3\) from the center, inside the guaranteed radius
\(200/21\). The list also contains \(20\); the check that the sum
generates \(10\mathbb Z[i]\) discards it. The recovered value
\(z/(1+1/y)=5+2s\) therefore admits
the generator \(2+\zeta\).

The original congruence gives a short independent check of the
entire output. A word with coefficients in \(\{0,\pm1\}\) evaluates
at \(-2\) to an integer of absolute value at most \(15\). If the word
is nonzero, its largest power of two outweighs the sum of the
smaller powers, so it misses the congruence. Through squared length
five, every other word has a single coefficient \(\pm2\) and at most
one further coefficient \(\pm1\). A lone \(\pm2\) misses. For two
coefficients the cancellation must match twice one of
\(1,-2,4,-8\) to another entry up to sign modulo \(17\).
These four entries lie in distinct sign classes, and \((-2)^4=-1\)
modulo \(17\). The resulting words are precisely
\(\{\pm\zeta^j(2+\zeta):0\le j<4\}\), all of squared length five.
Multiplying \(2+\zeta\) by the unit \(1+s\) gives another generator of this ideal, with
squared length \(\av((5+2s)(1+s)^2)=23\).

\paragraph{Why the smaller-field radius uses a second moment.}
In the example the conjugates of \(z\) coincide. In the sparse argument
of Section~\ref{sec:sparse-ternary}, their dispersion also enters:
the average squared distance to a scalar \(b\) is
\(\av z^2-2b\av z+b^2\). Here is the moment estimate for that calculation.
Write \(k=n\theta\), \(H_\omega=|f(\omega)/\sqrt{k}|^2\), and
\(D_\omega=H_\omega+H_{-\omega}\). Suppose \(k\ge\log^2 n\).
In the expansion of \(\mathbb E|f(\omega)/\sqrt{k}|^6\), an index
occurring only once gives zero. Terms with \(j\) distinct indices, for
\(1\le j\le3\), contribute in absolute value at most
\(O(n^j\theta^j/k^3)\), since the factors have bounded modulus and each
distinct coefficient must be nonzero. Hence
\(\sup_\omega\mathbb E D_\omega^3=O(1)\).
The joint Gaussian limit proved in that section applies to the bounded
test \(\min(D_\omega^2,M^2)\). The expected tail lost from its empirical
average is at most \(\mathbb E\av D_\omega^3/M=O(1/M)\).
Letting \(M\) increase gives \(\av D_\omega^2\to6\) in probability,
the second moment of the sum of two independent mean-one exponentials.
Together with \(\av D_\omega\to2\), this justifies the variance used
in the radius test. At these densities conditioning on a nonzero
sample preserves the limit because \(\Pr(f=0)\le e^{-k}\).

\section{The typical spectrum and the cost of exact enumeration}
\label{sec:random-principal-probability}

Write $f=\sum_{a=0}^{n-1}\xi_a X^a$, where $n$ is a power of two and
the $\xi_a$ are independent copies of a bounded, centered integer
variable with variance $v>0$. At each root $\omega$ of $X^n+1$ put
$Z_\omega=f(\omega)/\sqrt{nv}$, $w_\omega=|Z_\omega|^2$ and
$s_\omega=w_\omega+w_{-\omega}$. Averages below run over all $n$ roots.
With natural logarithms, the empirical moments satisfy
\begin{equation}
\label{eq:filter-spectrum}
\begin{gathered}
 \av\log w\longrightarrow-\gamma,\qquad
 \av\log s\longrightarrow1-\gamma,\qquad
 \av s\longrightarrow2,\qquad \av s^2\longrightarrow6,\\
 \av w\longrightarrow1,\qquad
 (\av w^{-1})/\log n\longrightarrow1 .
\end{gathered}
\end{equation}
in probability, where $\gamma$ is Euler's constant. The exceptional event $f=0$ is
included in the failure probability.

\paragraph{Small values of a Fourier coefficient.}
Uniformly in $\omega$ and $n^{-1}\le u\le1$,
\begin{equation}
 \Pr(|Z_\omega|\le u)\le C u^2.                         \label{eq:filter-disk}
\end{equation}
All unspecified constants depend only on the coefficient law.
For $Y=\xi_0/\sqrt v$ choose two atoms a distance $b>0$ apart.
Expanding $|\mathbf E e^{itY}|^2$ using an independent copy gives
\[
 |\mathbf E e^{itY}|\le\exp[-c\,\operatorname{dist}(bt,2\pi\mathbf Z)^2].
\]
For the planar characteristic function $\phi$ of $Z_\omega$ the
arguments of these factors are $q\cos\theta_a$, where
$q=|\eta|/\sqrt n$ and the $\theta_a$ form an equally spaced grid
modulo $\pi$. Indeed every odd exponent of a $2n$th root is coprime to
$n$. For $q\le q_0$ with $bq_0<1$, the identity
$\sum_a\cos^2\theta_a=n/2$ gives $|\phi(\eta)|\le e^{-c|\eta|^2}$.
For $q_0\le q\le3\sqrt n$, an interval next to a perpendicular
direction has $q|\cos\theta|\in[q_0/4,q_0/2]$. Its length is at least
$q_0/(4q)$, so it contains at least $c n/q$ grid points for large $n$.
Their factors give $|\phi(\eta)|\le e^{-c\sqrt n}$.
The product of $(\sin t/t)^2$ in the two real coordinates majorizes a
positive constant on the unit disk and has bounded Fourier transform
supported in $[-2,2]^2$. Scaling and Fourier inversion bound the
probability in \eqref{eq:filter-disk} by
$C u^2\int_{|\eta|\le3/u}|\phi(\eta)|\,d\eta$. The integral is
bounded by the preceding estimates.

\paragraph{The sum at two embeddings.}
For any fixed number of distinct frequencies modulo complex
conjugation, the corresponding real and imaginary coordinates converge
jointly to independent normals of variance $1/2$. Their covariance
matrix is exactly $I/2$ by Fourier orthogonality, and the independent
summands have size $O(n^{-1/2})$, so the triangular-array central limit
theorem applies along every sequence of such frequencies. For $n\ge4$,
$\omega$ and $-\omega$ are distinct modulo conjugation. For a bounded
continuous function of $(w_\omega,w_{-\omega})$, its empirical average
therefore converges in probability to its expectation on two
independent mean-one exponentials. Indeed, in the variance sum all
but $O(n)$ of the $n^2$ pairs of summands use disjoint conjugacy classes
and have covariance $o(1)$ uniformly.

The normalized real and imaginary sums have uniform Gaussian tail
bounds by boundedness and independence. This controls all fixed
positive moments. For the lower logarithmic tail, \eqref{eq:filter-disk}
gives $\Pr(\min_\omega w_\omega<n^{-2})=O(n^{-1})$.
Above this cutoff, the expected contribution of the negative logarithm
in excess of $L$ is bounded by $\int_L^{2\log n}Ce^{-u}\,du$.
The same bound applies to $s\ge w$. Truncation now permits the
logarithms and second moments in \eqref{eq:filter-spectrum}. The sum of
two mean-one exponentials has density $xe^{-x}$ on $x>0$. Integration
against this density and against $e^{-x}$ gives the four limits in
the first line. Parseval gives $\av w=\sum_a\xi_a^2/(nv)\to1$.
In particular $\av\log(1+w_\omega/w_{-\omega})\to1$.
The empirical law of $w_\omega/s_\omega$ tends weakly in probability
to the uniform law on $[0,1]$, by the ratio of one exponential to
the sum of the two. The only discontinuity is at the origin, a set of
limiting probability zero. For $z=h+\tau h$
with $h=c f\bar f$ and $g=\GM(z)$ this gives
$g/(cnv)\to g_*=e^{1-\gamma}$ and $\av z/g\to2/g_*<1.32$.
The squared distance from $z$ to the rationally approximable center
$4g/3$, divided by $g^2$, converges to
$2/g_*^2+(2/g_*-4/3)^2<(20/21)^2$.

\paragraph{The reciprocal moment.}
Let $S_t=\av e^{-t w_\omega}$ and $T=n/(\log n)^2$.
To control its integral, collect either one Fourier value or two
distinct nonconjugate values in a real vector of dimension $m=2$ or
$4$. For $|\eta|\le c_0\sqrt n$ its characteristic function differs
from $e^{-|\eta|^2/4}$ by at most
$C n^{-1/2}|\eta|^3e^{-c|\eta|^2}$. Indeed the sum of the cubic
remainders in the logarithms of the individual factors is at most
$C|\eta|^3/\sqrt n$. For small fixed $c_0$ the real parts of both
logarithms are at most $-c|\eta|^2$ by orthogonality. Integrating the
exponential along the segment between the logarithms gives the bound.
The Fourier transform of $e^{-t|x|^2}$ is a constant times
$t^{-m/2}e^{-|\eta|^2/(4t)}$. Its mass outside this disk is
$O(e^{-c n/t})$ for $1\le t\le T$. Inside, the preceding error is
integrable. Thus
\[
 \mathbf E S_t=(1+t)^{-1}+O(n^{-1/2}/t+e^{-cn/t}),\qquad
 \operatorname{Var}S_t=O\bigl((nt)^{-1}+n^{-1/2}t^{-2}+e^{-cn/t}\bigr).
\]
For the variance, the four-dimensional Gaussian has independent
blocks, so a nonconjugate pair contributes error
$O(n^{-1/2}t^{-2}+e^{-cn/t})$. The at most $2n$ remaining pairs each
contribute $O(1/t)$. The $L^2$ triangle inequality bounds the standard
deviation of $\int_1^T S_t\,dt$ by
$O(\sqrt{T/n}+n^{-1/4}\log T+T e^{-cn/(2T)})=o(1)$. Its mean is
$\log T+O(1)$.

Set $b_n=1/(n\log n)$. With probability $1-O(1/\log n)$ every
$w_\omega\ge b_n$ by \eqref{eq:filter-disk}. To recover
$1/w=\int_0^\infty e^{-tw}\,dt$, the range $[0,1]$ costs at most one.
The expected remaining tail $e^{-Tw}/w$ on $w\ge b_n$ is
$O(1+\log(1/(Tb_n)))=O(\log\log n)$ per frequency. To see this, use
\eqref{eq:filter-disk} on successive doubling intervals starting at
$b_n$ up to $1/T$. Above $1/T$ the interval contributions up to $1$
decay as $O(e^{-2^j})$, and $w\ge1$ costs at most one. Markov's
inequality at $\epsilon\log n$ for each fixed $\epsilon>0$ proves the
last limit in \eqref{eq:filter-spectrum}.

\paragraph{Counting the exact search.}
In the recovered rotation basis let $H$ be the rational Gram matrix.
Its diagonal is constant $a$, and that of $H^{-1}$ is constant $b$.
The spectral formula gives $ab=(\av w)(\av w^{-1})$, independent of
the common scale. The dual coordinate covector has norm $\sqrt b$,
vanishes on the preceding basis vectors and takes value one on the
current vector. Thus each squared Gram--Schmidt length is at least $1/b$.
In exact Fincke--Pohst enumeration through squared radius $a$, moving
$j\ne0$ integers away from the nearest choice at a coordinate costs
at least $(|j|-1/2)^2/b\ge |j|/(4b)$. Fix a tie convention.
Every feasible prefix is specified by its level and at most
$\lfloor4ab\rfloor$ signed unit displacements at named coordinates.
Padding with a null symbol bounds their number by
$(n+1)(2n+1)^{\lfloor4ab\rfloor}$. Rational square completion and
integer interval endpoints cost polynomially many bit operations per
prefix in the written input size. The cap contains a full basis.
Sorting the output by squared length gives the whole first shell and
independent witnesses for all successive minima. By
\eqref{eq:filter-spectrum}, $ab\le3\lceil\log_2(2n)\rceil$ with
probability tending to one. On each input passing this computable
test the enumeration costs $\exp(O(\log^2(2n)))$ times a polynomial
in the input length.

\paragraph{Completion of Theorem~\ref{thm:main}.}
The spectral limits put the true ratio inside the strict filtration bound and the true sum inside the guaranteed list radius with probability tending to one. On the same event the physical enumeration passes its product bound. Make a bounded quantum trial for the first filtration and for the smaller-field decoding problem associated to each of the at most 127 candidate ratios. If none gives a basis satisfying the checks, repeat the pass. The correct branch succeeds with constant probability and every accepted answer is exact by complete enumeration. Thus the expected number of passes on a good input is bounded by an absolute constant. A fixed number of passes suffices for a bounded-error version. This proof charges failed branches as well as the successful branch. The finite dimensions \(n<4\) can be solved by ordinary fixed-dimensional lattice algorithms.
\begin{corollary}
Theorem~\ref{thm:main} also holds for independent discrete Gaussian coefficients \(\Pr(f_j=b)\propto\exp(-\pi b^2/s_n^2)\) at any widths \(s_n\ge s_0>0\), with constants depending on \(s_0\).
\end{corollary}
\begin{proof}
After division by their standard deviation the coefficients have uniformly bounded moments and uniformly subgaussian tails. For large widths this follows by comparison of the sums with Gaussian integrals, bounding the variance below using the integers in \([s_n/2,s_n]\). On a compact interval of widths the same bounds follow by continuity. For these normalized variables the characteristic function \(\phi\) satisfies \(|\phi(v)|\le\exp(-c v^2)\) for \(|v|\le c_0\), uniformly, by the third-moment Taylor estimate and unit variance. This replaces the bounded-coefficient estimate in the disk proof: in the intermediate-frequency range it uses only factors whose projected arguments lie in a fixed subinterval of \((0,c_0)\). The two-frequency heat estimate uses the same uniform third moment. Subgaussian tails justify the moment truncations for the sum. The rest of the probability proof and the exact algorithm are unchanged.
\end{proof}
\section{Sparse ternary filters}\label{sec:sparse-ternary}

\begin{theorem}\label{thm:sparse-ternary}
Suppose the coefficients of \(f\in\Rring\) independently take the values
\(1,-1,0\) with probabilities \(\theta/2,\theta/2,1-\theta\).
Uniformly over \(0<\theta\le1\), conditional on \(f\ne0\), a fraction
\(1-o(1)\) of these filters admit recovery of the full shortest shell and
witnesses for all successive minima from the marked Gram matrix, even when
the planted metric is multiplied by an unknown common positive rational scale. On each such input the
algorithm has zero output error and expected quantum bit complexity
\(\exp(O(\log^3(2n)))\operatorname{poly}(\text{input bits})\).
It does not require \(\theta\).
\end{theorem}

\begin{proof}
Put \(k=n\theta\) and first suppose \(k\ge\log^2 n\).
For every primitive root \(\omega=e^{a\pi i/n}\), the normalized sum
\(Z=f(\omega)/\sqrt{k}\) satisfies
\[
  \Pr(|Z-z|\le s)\le Cs^2
       \qquad(z\in\mathbb C,\quad n^{-1}\le s\le1)
\]
with an absolute constant. To prove this, write \(u=|\xi|/\sqrt{k}\) and
\(F_j=u\cos(aj\pi/n-\phi)\) in the Fourier direction \(\phi\).
Each characteristic-function factor \(1-\theta+\theta\cos F_j\)
has modulus at most \(\exp(-c\theta\,\operatorname{dist}
(F_j,\pi\mathbb Z)^2)\). For \(u\le1\), summing squared cosines bounds
the product by \(e^{-c|\xi|^2}\).
For \(1\le u\le n/(8\pi)\), choose a shift \(h\) so the amplitude of
\(F_{j+h}-F_j\) lies in \([1/8,1/4]\). The available amplitudes include
\(2u\sin(\pi l/(2n))\) for \(0\le l\le n\), since \(a\) is odd, and successive
values differ by at most \(1/8\).
The mean square of this difference is half its squared amplitude. By the
triangle inequality modulo \(\pi\), it is at most four times the mean
squared distance of \(F_j\) to \(\pi\mathbb Z\), averaging over \(2n\)
sites. The latter average agrees over \(n\) sites by sign symmetry.
Hence the product is at most \(e^{-c'k}\). Smoothing the disk indicator by
two scaled squared sinc factors bounds its probability by \(Cs^2\) times
the integral of the absolute characteristic function over
\(|\xi|\le3/s\). The Gaussian part contributes \(O(1)\) and the rest
\(O(n^2e^{-c'k})\).

Put \(H=|Z|^2\) and let \(\tau\) flip the root sign. At two sign-flipped roots the Fourier sums converge
jointly to independent standard circular Gaussians. Distinct pairs
disjoint up to conjugation also have independent joint limits. Fourier
orthogonality gives real covariance \(I/2\), and the fixed-dimensional
Lindeberg condition follows from the \(O(k^{-1/2})\) summand bound.
These limits hold along any admissible sequence of roots. Only \(O(n)\)
ordered pairs of pairs overlap up to conjugation, so empirical averages
of bounded continuous pair tests converge in probability by their
variances. With probability \(1-O(1/n)\) every \(H\ge n^{-2}\).
After clipping there, the preceding small-ball bound gives expected
negative-log tail \(O((1+L)e^{-L})\) above cutoff \(L\), also for the
paired sum. Bounded first moments control upper log tails. Thus
\(\av\log H\to-\gamma\) and \(\av\log(H+\tau H)\to1-\gamma\) in
probability, while \(\av H=\#\operatorname{supp}(f)/k\to1\).
The ratio-to-sum acquisition therefore applies. Integrating the same bound
gives \(\mathbb E\min(n^2,H^{-1})=O(\log n)\). Markov's inequality and the
simultaneous clipping event bound the measured trace product by
\(O(\log^2 n)\) with probability \(1-o(1)\). Enumeration in a verified
chart through the common axis energy then has the stated cost \cite{fp}.

For \(k<\log^2 n\), set \(s=\lceil 10\log^2(2n)\rceil\).
The binomial upper tail is at most \((ek/s)^s\). Conditioning on \(f\ne0\)
divides this bound by at least \(1-e^{-1}\) if \(k\ge1\) and by at least
\(k/2\) otherwise, so support at most \(s\) suffices uniformly.
Try every nonzero ternary \(g\) on at most \(s\) sites. From its model
Gram \(G_g\) and the input Gram \(G\), test the required rational scale
\(c=(\det G/\det G_g)^{1/n}\). In the input ideal chart \((I,q_\alpha)\)
test \(I\bar I=w\Rring\) for \(w=cg\bar g/\alpha\), then compute a
generator \(v\) with \(v\bar v=w\) by \cite[Theorem~1.3]{lensil}.
Any verified match suffices. Enumerate ordinary integer coefficient words
of squared norm at most \(\|g\|^2\), test membership in \(g\Rring\),
and transport the answers through the isometry. This ball contains
\(n\) independent rotations of \(g\). Both the template list and the
ambient ball cost \(n^{O(s)}\), since every word in the ball uses at most
\(s\) signed unit-coordinate increments. Dovetail this deterministic
search with the spectral algorithm.
\end{proof}

\paragraph{Expectation over every nonzero draw.}
Let \(K=|\operatorname{supp} f|\) and
\(B_n(j)=\#\{z\in\mathbb Z^n:\|z\|^2\le j\}\).
Continuing the verified classical template search by increasing support
returns the full first shell by level \(K\), in polynomial bit overhead
times \(B_n(K)\). Every tried template is in that ball, and each feasible
enumeration prefix extends by zeros. For one first and its independent
rotations, \href{https://arxiv.org/abs/quant-ph/9607014}{Dürr--Høyer
minimum finding} costs polynomial overhead times \(\sqrt{B_n(K)}\) in
expectation, with success at least \(2/3\) on each input. Index templates
by subsets and signs, amplify each finite search to miss probability
\(2^{-100n}\), and verify matches. After all misses use the classical
search. The true level contains a match, so the probability of paying
any later costs is at most \(2^{-100n}\), and their worst size is
polynomial overhead times \(B_n(n)+3^n<2\cdot12^n\). Rank the final
ball by the integer recurrence
\(B_s(j)=\sum_{a^2\le j}B_{s-1}(j-a^2)\), then minimize over its actual
nonzero ideal members, retaining the template as an incumbent.

For \(\alpha=1,1/2\), use
\(B_n(j)\le2^j\binom{n+j}{j}\le(4n)^j/j!\) and
\(\Pr(K=j)\le(n\theta)^j/j!\).
Writing \(x=n\theta(4n)^\alpha\), the positive-index sum for
\(\mathbb E[B_n(K)^\alpha\mathbf1_{K>0}]\) is at most
\(x\exp((1+\alpha)x^{1/(1+\alpha)})\) by the exponential series.
Division by \(\Pr(K>0)\ge\min(1,n\theta)/2\) gives full conditional
means of \(\exp(O(n\sqrt\theta))\) classically and
\(\exp(O(n\theta^{2/3}))\) quantumly, times a fixed polynomial in \(n\)
and the maximum written input length. Thus the respective strict
quasipolynomial ranges are \(\theta=O(\log^4(2n)/n^2)\) and
\(\theta=O(\log^3(2n)/n^{3/2})\).

\section{Finite checks and the boundary of the argument}
We tested the two arithmetic steps on 48 inputs. For each degree we used eight sign polynomials and eight uniform ternary polynomials. The input ideal determines the candidate residue and the metric of the first-stage polynomial lattice. The planted value was used to score the sufficient inequalities. The following counts use the rank-128 Chebyshev bound, the specified rank-one ball in the smaller field, and the final enumeration bound.
\begin{center}
\begin{tabular}{rrrr}\toprule
Degree & Inputs & Ratio inequality passed & All three passed\\\midrule
8 & 16 & 11 & 9\\
16 & 16 & 6 & 4\\
32 & 16 & 11 & 9\\\midrule
Total & 48 & 28 & 22\\\bottomrule
\end{tabular}
\end{center}
The congruence and the reconstructed sum ideal held in all 48 cases. On the 32 inputs of degrees eight and sixteen a separate classical experiment took short polynomials from LLL-reduced bases in ranks two and three. Their roots included the planted ratio in 16 cases. These experiments measure finite-dimensional coverage and provide checks on the ideal arithmetic. They used ordinary classical arithmetic. The running-time assertion uses the quantum theorems cited above.

The method recovers a basis from the value of a generator. To see why
it does not immediately extend to a search for the value of an
arbitrary short vector, take \(0\ne x\in I\) and form
\(C=(x)I^{-1}\), where \((x)=xR\). This is an integral ideal since
\(xR\subseteq I\). Its conjugate \(\bar C\) gives
\[
    (\alpha x\bar x)= (\alpha I\bar I)\,C\bar C=V\,C\bar C .
\]
When \(x\) generates \(I\), the factor \(C\bar C\) is the unit ideal
\(R\). In general the ideal of the ratio for \(x\) is
\((V/\tau V)(C\bar C/\tau(C\bar C))\), whose second factor is unknown.
This is the step at which a search starting from an arbitrary short
vector would need further information. For a related result on
recovering a Hermitian value when its rational ray is already known,
see the
\href{https://github.com/sashakolpakov/hooiwagen/blob/d13b9cc7b77756fad3a4669641f3067b5208b95f/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md#19-integral-content-supplies-a-second-cap-test}{companion reference, Chapter~47, Section~19}.

\par\smallskip\noindent OpenAI Codex assisted with the mathematical arguments, drafting and computational checks.
\par\smallskip\noindent Related material appears in \href{https://github.com/sashakolpakov/hooiwagen/blob/main/manuscripts/reference/main.pdf#nameddest=ref:random-principal-ideals}{Integral metrics, tensor tags, and exact lattice readout}.
\end{document}